\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\permanent}{per}
\newcommand{\F}{\mathrm F}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}

\newcommand{\T}{\mathsf T}

\title[Bounds for Gyires's permanent ratio]{A seventh-root neighbourhood and six-permutation mixtures for Gyires's permanent ratio}
\author{Jiayuan Wang}
\author{Qirui Zhu}
\hypersetup{
  pdftitle={A seventh-root neighbourhood and six-permutation mixtures for Gyires's permanent ratio},
  pdfauthor={Jiayuan Wang and Qirui Zhu},
  pdfsubject={Permanent inequalities for doubly stochastic matrices},
  pdfkeywords={permanent, doubly stochastic matrix, Gyires conjecture, exact computation}
}

\begin{document}
\begin{abstract}
We prove the stronger Gram form of Gyires's permanent-ratio inequality on the
Frobenius ball of radius \(1/(24n^{1/7})\) about the uniform doubly stochastic
matrix for every \(n\ge5\). The proof combines a matching expansion with
complex Gaussian estimates that separate the large and small singular values
of the perturbation. In order five we also prove a radius of \(51/100\) by
an explicit quartic sum of squares. We record a constant-radius consequence
of a contemporary coefficient estimate. A computer-assisted proof establishes
the Gram inequality for every five-by-five convex combination of at most
six permutation matrices. It accounts for all \(256{,}751\) row--column
orbits, using \(5{,}723{,}784\) coefficient-certificate leaves and a
block reduction for the disconnected supports. In each result equality
is attained only at the uniform matrix. The full conjecture remains open.
\end{abstract}
\maketitle

\section{Introduction and main results}
Let \(\Omega_n\) be the set of real nonnegative \(n\)-by-\(n\) matrices
with all row and column sums one. Write \(J_n=\one\one^\T/n\) and
\(c_n=n!/n^n\). Gyires's conjecture \cite{gyires,cheon} is
\begin{equation}\label{eq:ratio}
 \frac{4\permanent(A)^2}
 {\permanent(AA^\T)+\permanent(A^\T A)+2\permanent(A^2)}\ge c_n
 \qquad (A\in\Omega_n),
\end{equation}
with equality precisely at \(J_n\). We study
\[
 H_n(A)=\permanent(A)^2-c_n\permanent(AA^\T).
\]
Section~\ref{sec:reduction} explains how simultaneous bounds for \(H_n(A)\)
and \(H_n(A^\T)\) imply \eqref{eq:ratio}.

\begin{theorem}\label{thm:radius}
For \(n\ge5\) and \(A\in\Omega_n\), suppose
\(\|A-J_n\|_\F\le 1/(24n^{1/7})\). Then \(H_n(A)\ge0\) and
\eqref{eq:ratio} holds. Equality in either statement is equivalent to \(A=J_n\).
\end{theorem}

\begin{theorem}\label{thm:sos}
For \(A\in\Omega_5\) with \(\|A-J_5\|_\F\le51/100\), the conclusions of
Theorem~\ref{thm:radius} hold.
\end{theorem}

\begin{theorem}\label{thm:six}
If \(A\in\Omega_5\) is a convex combination of at most six
permutation matrices, then \(H_5(A)\ge0\) and \eqref{eq:ratio} holds.
Equality in either statement is equivalent to \(A=J_5\).
\end{theorem}

\section{Related work}
Chang proved the inequality in order three and under the entrywise
condition \(\min_{ij} A_{ij}\ge(n-2)/(n-1)^2\) \cite{chang,cheon}.
Ozols gives the full order-four Gram and ratio inequalities with
their equality cases in Lean \cite{ozols}. His finite checks use
\texttt{native\_decide}, with compiler and runtime trust. Lavi's public
project record \cite{lavi} reports the radius \(3/[4(n-1)]\) for
\(n\ge5\), two-permutation mixtures in every order and mixtures of at most
three permutations in order five. The contemporary public work
\cite{spectral} gives both Gram inequalities under
\(\|A-J_n\|_{\mathrm{op}}\le1/5000\).
Its companion coefficient estimate \cite{centered} provides a route
to a constant Frobenius radius, as explained below.
Theorem~\ref{thm:radius} gives an independent estimate via mixed
coefficients and improves the constant Frobenius guarantee over a
finite range of orders. The complex Gaussian representation and
positive semidefinite L\"owner monotonicity are classical \cite{anari}.
Han and Niles-Weed \cite[Sections 4--5]{han} give closely related
centered elementary-symmetric estimates and Gaussian spectral bounds
for positive semidefinite doubly stochastic permanents.

The symmetric positive semidefinite class and its two-sided permutation
orbit also satisfy the Gram bound by a direct classical argument.
A positive semidefinite \(S\in\Omega_n\) has eigenvalues in \([0,1]\),
so \(S^2\preceq S\) and \(\permanent(S^2)\le\permanent(S)\).
The van der Waerden inequality with uniqueness \cite{egorychev,falikman}
implies strictness away from \(J_n\).
The Gram bound is invariant under independent row and column permutations,
so it extends to \(A=PSQ\) and to \(A^\T\). This class was also
recorded in contemporary public work \cite{orbitprior}.

\section{Gram reduction and matching coefficients}\label{sec:reduction}
For the unit symmetrisation \(v\) of
\(e_1\otimes\cdots\otimes e_n\),
\(\permanent(M)=\langle v,M^{\otimes n}v\rangle\).
Apply Cauchy--Schwarz to \((A^\T)^{\otimes n}v\) and \(A^{\otimes n}v\)
to obtain \(g+h-2z\ge0\), where \(g=\permanent(AA^\T)\),
\(h=\permanent(A^\T A)\) and \(z=\permanent(A^2)\). The diagonals of
\(AA^\T\) and \(A^\T A\) are at least \(1/n\), and all three matrices
have nonnegative entries. Thus the denominator is at least \(2/n^n\).
The numerator in the cross-multiplied difference is
\begin{equation}\label{eq:reduce}
 4\permanent(A)^2-c_n(g+h+2z)
 =2H_n(A)+2H_n(A^\T)+c_n(g+h-2z).
\end{equation}
All three classes in our theorems are closed under transposition.

For a matrix \(M\) let \(e_m(M)\) be the weighted \(m\)-matching sum,
the sum of the permanents of all \(m\)-by-\(m\) submatrices, with \(e_0=1\).
For a vector \(x\), \(e_m(x)\) denotes the elementary symmetric polynomial.
Let \(w_{n,m}=n^m/(n)_m\), with \((n)_m=n(n-1)\cdots(n-m+1)\). Expanding
along the positions selected from \(M\) gives
\begin{equation}\label{eq:expansion}
 \frac{\permanent(J_n+M)}{c_n}=\sum_{m=0}^n w_{n,m}e_m(M).
\end{equation}
The product \(w_{n,m}=\prod_{j=0}^{m-1}(1-j/n)^{-1}\)
decreases in \(n\) and is at most \(m^m/m!\le e^m\), by integrating
\(\log x\) from \(1\) to \(m\).

Let \(U=\one^\perp\), \(\Pi=I-J_n\), and let \(E=A-J_n\).
Set \(r=\|E\|_\F\), \(G=EE^\T\), and use
\(R_i=\sum_j E_{ij}^2,\ C_j=\sum_i E_{ij}^2\). Thus \(E=\Pi E\Pi\)
and \(AA^\T=J_n+G\). On the space of zero row and column sums,
\begin{align}
 e_1(E)&=0,\quad e_2(E)=r^2/2,\quad e_3(E)=\tfrac23\sum_{ij}E_{ij}^3,\notag\\
 e_4(E)&=\tfrac18r^4-\tfrac34\Big(\sum_iR_i^2+\sum_j C_j^2\Big)
       +\tfrac14\|G\|_\F^2+\tfrac32\sum_{ij}E_{ij}^4. \label{eq:e4}
\end{align}
To see these identities, write \(m!e_m\) as a sum over two injective
\(m\)-tuples and apply partition-lattice inclusion--exclusion separately
to the two tuples. A partition \(\pi\) has weight
\(\prod_{B\in\pi}(-1)^{|B|-1}(|B|-1)!\). A singleton kills the summand by
a vanishing line sum. In degree four the single block paired with itself
gives weight \(36\), its pairings with the three two-block matchings
give \(-18\) in either order, and equal and unequal pairs of matchings
give \(3\) and \(6\), respectively.

The same expansion gives, with \(d_m\) the number of derangements of \(m\),
\begin{equation}\label{eq:mobius}
 |e_m(E)|\le \frac{d_m^2}{m!} r^m.
\end{equation}
Indeed, a pair of partitions produces a bipartite multigraph of minimum
degree two whose edges carry \(|E_{ij}|\). At each left vertex apply
H\"older with all exponents the degree, then use the monotonicity of
counting \(\ell^p\) norms to replace each by its \(\ell^2\) norm.
The resulting edge functions depend only on the right endpoint.
Applying the same argument there yields \(r^m\). The total absolute
weight of the singleton-free partitions is \(d_m\), by cycle decomposition.

We also have \(e_4(E)\ge-r^4/2\). In fact,
\(\|G\|_\F^2\ge(\sum_iR_i^2+\sum_jC_j^2)/2\), and
\(\sum_iR_i^2+\sum_jC_j^2\le r^4+\sum_{ij}E_{ij}^4\).
The last inequality follows by expanding the squares of the row and
column sums of \(E_{ij}^2\).

For a probability row \(x\) and \(v_i=x_i-1/n\),
\begin{equation}\label{eq:cubic}
 \sum_i v_i^3\ge-\frac{n-2}{n(n-1)}\sum_i v_i^2.
\end{equation}
With \(p_j=\sum_i x_i^j\), the difference is
\(p_3-(1/n+1/(n-1))p_2+1/[n(n-1)]\). At the boundary
\(p_3\ge p_2^2\) and \(p_2\ge1/(n-1)\) by Cauchy--Schwarz.
At an interior minimum the derivatives of the same cubic in each
coordinate agree. They form a quadratic, with at most one coordinate
at its smaller root by the second-order condition along a coordinate
difference. At \((1-(n-1)b,b,\ldots,b)\) the difference is
\((n-2)(nb-1)^2(1-(n-1)b)/n\), which is nonnegative.

\section{Gaussian estimates}
A standard complex Gaussian \(g\) has
\(\E[g^a\overline g^{\,b}]=\delta_{ab}a!\).
Expanding independent coordinates gives the Gaussian matching
identity \(\E[e_m(\alpha)e_m(\beta)]=e_m(M)\) whenever \(\alpha\)
is linear in independent complex Gaussians, \(\beta\) is conjugate
linear in the same Gaussians, and \(\E[\alpha_i\beta_j]=M_{ij}\).
In particular \(e_m(M)=\E|e_m(\alpha)|^2\ge0\) for a positive
semidefinite covariance \(M\).

\begin{lemma}\label{lem:gaussian}
For \(E=\Pi E\Pi\), nuclear norm \(S\), and operator norm \(s\),
\begin{align}
 |e_m(E)|&\le (e(S/m+s))^m, \label{eq:nuclear}\\
 |e_m(E)|^2&\le e_m(EE^\T)e_m(\Pi), \label{eq:fock}\\
 w_{n,m}|e_m(E)|&\le
 \big[e^{5/4}\sqrt{1+1/m}\sqrt{1+\sqrt{2n/m}}\,r\big]^m. \label{eq:fockbound}
\end{align}
\end{lemma}
\begin{proof}
Use a singular value decomposition with singular vectors \(u_j,v_j\in U\)
and singular values \(\sigma_j\). Couple
\(\alpha=\sum_j\sqrt{\sigma_j}g_j u_j\) and
\(\beta=\sum_j\sqrt{\sigma_j}\overline g_j v_j\).
Phase orthogonality gives the generating function
\(\sum_m e_m(E)z^m\) as the expectation of
\(\prod_i(1+\sqrt{\rho}e^{i\theta}\alpha_i)
             \prod_i(1+\sqrt{\rho}\beta_i)\), where \(z=\rho e^{i\theta}\).
Use \(|1+y|\le e^{\Re y+|y|^2/2}\) and cancel the linear sums.
The modulus is bounded in expectation by
\(\prod_j(1-\rho\sigma_j)^{-1}\) for \(\rho<1/s\). Its logarithm is
at most \(\rho S/(1-\rho s)\). Cauchy's coefficient formula at
\(\rho=m/(S+ms)\) proves \eqref{eq:nuclear}; \(E=0\) is immediate.
For \eqref{eq:fock}, replace the two weights \(\sqrt{\sigma_j}\)
by \(\sigma_j\) and \(1\), respectively, completing the right basis
through the zero singular subspace. Apply Cauchy--Schwarz in Gaussian
\(L^2\).

Finally, expanding \(xI+(1-x)J_n\) along the diagonal gives
\begin{align}
 \frac{\permanent(J_n+x\Pi)}{c_n}
 &=(1-x)^n\sum_{k=0}^n\frac{(nx/(1-x))^k}{k!}\notag\\
 &\le\exp(nx^2/(1-x)),\qquad 0<x<1.\label{eq:proj}
\end{align}
The last step uses
\(\log(1-x)+x/(1-x)\le x^2/(1-x)\).
Every coefficient on the left is nonnegative. Take
\(x=\sqrt m/(\sqrt{2n}+\sqrt m)\) to bound \(w_{n,m}e_m(\Pi)\)
by \([e^{1/2}(1+\sqrt{2n/m})]^m\).
Use \eqref{eq:nuclear} on \(EE^\T\), whose nuclear and operator norms
are \(r^2\) and at most \(r^2\), and \(w_{n,m}\le e^m\).
This gives \eqref{eq:fockbound}.
\end{proof}

\begin{lemma}\label{lem:saddle}
Let \(0\le x\le1/10\), and let \(B=\Pi B\Pi\succeq0\) have positive
eigenvalues \(\lambda_j\). If \(z\ge0\) and \(6z\lambda_j<1\) for all \(j\),
then
\[
 \frac{\permanent(J_n+x\Pi+zB)}{c_n}
 \le 2\exp(nx^2/(1-x))\prod_j(1-6z\lambda_j)^{-1}.
\]
\end{lemma}
\begin{proof}
Integrate first over the independent Gaussian coordinates of covariance
\(xI\). The remaining integrand is
\(\prod_i(x+|\sqrt{(1-x)/n}\,g_0+\sqrt z\,h_i|^2)\), where \(h\)
is independent of \(g_0\), has covariance \(B\), and has zero coordinate sum.
Write \(t=|g_0|^2\) and \(a=x+(1-x)t/n\).
On \(t\ge n/5\), \(a\ge9/50\). Factor out \(a^n\) and bound each
factor \(1+y\) by \(e^y\). The cross terms sum to zero and the product
is at most \(a^n\exp(6z\|h\|^2)\). By \eqref{eq:proj}, the expectation
of \(a^n/c_n\) is at most \(\exp(nx^2/(1-x))\).
On \(t<n/5\), arithmetic--geometric mean bounds the product by
\((3/10+z\|h\|^2/n)^n\). Dividing by \(c_n\ge e^{-n}\) bounds this by
\(\exp(6z\|h\|^2)\), because \(3e/10<1\) and \(10/3<6\).
Each \(|g_j|^2\) is exponential of mean one, giving the stated product.
\end{proof}

\begin{lemma}\label{lem:mix}
If \(5\le m\le n/162\), then
\begin{equation}\label{eq:mix}
 w_{n,m}|e_m(E)|\le 4(m+1)^2 e^{\sqrt{m}/e}
 \max\left\{\frac{9rn^{1/4}}{m^{3/4}},\,32e^{3/4}r\right\}^{m}.
\end{equation}
\end{lemma}
\begin{proof}
Assume \(r>0\), and split the singular values at \(r/\sqrt m\).
On the large part the nuclear sum \(S_B\) is at most \(r\sqrt m\)
and its largest value \(s_B\) at most \(r\). On the small part the
sum of squared singular values is at most \(r^2\) and each is at most
\(r^2/m\). In the Gaussian construction of Lemma~\ref{lem:gaussian}
use weights \((\sqrt{\sigma_j},\sqrt{\sigma_j})\) on the large
part and \((\sigma_j,1)\) on the small part. For \(a+b=m\), let
\(F_{a,b}(u,v)=[\xi^a\eta^b]\prod_i(1+\xi u_i+\eta v_i)\).
Rotating the large Gaussian coordinates annihilates all cross terms
with different large degrees. If \(I_{a,b}\) and \(K_{a,b}\) are the
two squared Gaussian \(L^2\) norms of \(F_{a,b}\), each multiplied by
\(w_{n,m}\), then the matching sum is at most
\(\sum_{a+b=m}\sqrt{I_{a,b}K_{a,b}}\).

The first product has modulus at most
\(\exp(|\xi|^2\|u\|^2+|\eta|^2\|v\|^2)\) by the zero sums.
Cauchy on the two circles, optimised separately, bounds
\(|F_{a,b}|^2\) by
\((2e/a)^a(2e/b)^b\|u\|^{2a}\|v\|^{2b}\).
A zero degree omits its factor. A zero vector makes any positive
degree in it vanish. Independently for the two norms,
a weighted sum of independent exponentials with weights \(d_j\)
has \(p\)-th moment \(p!h_p(d)\). Here
\(h_p(d)\le[e(\sum_jd_j/p+\max_j d_j)]^p\), by bounding
\(\log\prod(1-td_j)^{-1}\) by \(t\sum_jd_j/(1-t\max_jd_j)\)
and selecting \(t=p/(\sum_jd_j+p\max_jd_j)\).
For \(p\ge1\), integration gives
\(\log(p!)\le\int_1^p\log t\,dt+\log p\), hence
\(p!(e/p)^p\le ep\). The bound \(e(p+1)\) also covers degree zero.
It follows that
\[
 I_{a,b}\le e^2(a+1)(b+1)
 [2e^2(S_B/a+s_B)]^a
 [2e^2(r^2/b+r^2/m)]^b .
\]
For the second norm, add an independent Gaussian to complete the
small covariance to \(\Pi\). Its degree-zero term in the added Gaussian
is the original polynomial, orthogonal to the terms of higher added
degree. The completed norm is the coefficient \([z^ax^b]\) in
\(w_{n,m}e_m(z|B|+x\Pi)\), where \(|B|\) is the right positive
semidefinite square root of \(B^\T B\) for the large singular part
of \(E\). All such coefficients in the permanent expansion are
nonnegative by the Gaussian identity. In Lemma~\ref{lem:saddle}
choose \(x=\sqrt b/(\sqrt{2n}+\sqrt b)\le1/19\)
and \(z=a/[6(S_B+a s_B)]\).
The corresponding exponent and logarithm are at most \(b/2\) and \(a\).
A zero degree is handled by the limit of its parameter to zero.
If the large part is zero, all positive large degrees vanish.
Thus
\[
 K_{a,b}\le 2[6e(S_B/a+s_B)]^a
             [e^{1/2}(1+\sqrt{2n/b})]^b .
\]
After taking square roots, the large part is bounded by
\((32r)^a e^{\sqrt m/e}\), using
\((\sqrt m/a)^a\le e^{\sqrt m/e}\) and \(4\sqrt{3}\,e^{3/2}<32\).
The small part is bounded by \((9r n^{1/4}/b^{3/4})^b\), using
\(b\le m\le n/162\),
\(1+\sqrt{2n/b}\le(19/18)\sqrt{2n/b}\), and
\(2e^{5/4}2^{1/4}\sqrt{19/18}<9\).
For \(\gamma=32r\) and \(d=9rn^{1/4}\), maximise
\((m-b)\log\gamma+b\log(d/b^{3/4})\) on \([0,m]\).
Its stationary point is \(b_*=(d/\gamma)^{4/3}/e\).
If \(b_*\ge m\) the maximum is at \(m\). Otherwise it is
\(m\log\gamma+3b_*/4\le m\log(\gamma e^{3/4})\).
The remaining sum of prefactors is at most \(4(m+1)^2\).
\end{proof}

\section{Proof of the universal radius}\label{sec:radius}
Let \(B_m=w_{n,m}|e_m(E)|\) and \(g_r=(74/5)r^2\).
In the domain \(g_r<1\), \eqref{eq:expansion},
\eqref{eq:cubic}, and \eqref{eq:nuclear} give
\begin{equation}\label{eq:master}
 \frac{H_n(A)}{c_n^2r^2}\ge
 P(n)-w_{n,4}r^2-\frac{n}{2(n-1)}r^2
       -\frac{g_r^3}{(1-g_r)r^2}
       -2\sum_{m=5}^n\frac{B_m}{r^2}.
\end{equation}
Here \(P(n)=n/(n-1)-4n/[3(n-1)(n-2)]\).
Indeed, write the normalized square as \(1+2(p-1)+(p-1)^2\),
where \(p=\permanent(A)/c_n\), and discard the square.
The Gram quadratic term uses \(\|G\|_\F^2\le r^4\).
For \(m\ge3\) its remaining terms are at most \(g_r^m\),
since \(e^2<37/5\), \(\|G\|_{S_1}=r^2\) and \(\|G\|_{\mathrm{op}}\le r^2\).
All error bounds divided by \(r^2\) can be evaluated at the upper
endpoint for \(r\). For the matching terms this follows from their
homogeneity, or from the positive powers \(r^{m-2}\) in the bounds.
Also \(P(n)=1-(n+6)/[3(n-1)(n-2)]\) increases for \(n\ge5\).
The other explicit errors in \eqref{eq:master} decrease with \(n\)
when evaluated at a nonincreasing endpoint.

For the low-degree range \(5\le m\le K<n\), use \eqref{eq:mobius}.
Writing \(K_+\ge K\), the ratio of consecutive bounds is at most
\begin{equation}\label{eq:q}
 q=\frac{n}{n-K_+}K_+r(265/264)^2.
\end{equation}
This follows from \(d_{m+1}=(m+1)d_m+(-1)^{m+1}\) and \(d_m\ge44\)
for \(m\ge5\). For \(q<q_*<1\), the contribution after division by \(r^2\)
is at most
\begin{equation}\label{eq:near}
 \frac{135}{8(1-q_*)}\left(\frac{n}{n-K_+}\right)^5r^3 .
\end{equation}
Here \(d_5/5!<3/8\).

\paragraph{Orders \(5\le n\le242\).}
Take \(r_0=1/24\).
For \(5\le m\le\min(n,10)\) apply \eqref{eq:mobius} with
\(w_{n,m}\le w_{m,m}\). For \(m\ge11\),
\eqref{eq:fockbound} has base below \(43/100\), since
\(\sqrt{484/11}<20/3\) and \(e^{5/4}<3491/1000\).
The bound in \eqref{eq:master} evaluated with \(P(5),w_{5,4}\)
and the Gram error at \(5\) is greater than \(1/4\).
Explicitly the matching error uses
\[
 \sum_{m=5}^{10}w_{m,m}\frac{d_m^2}{m!}r_0^{m-2}
    +\frac{(43/100)^{11}}{(1-43/100)r_0^2}.
\]
This covers the required seventh-root radius in these orders.

\paragraph{A fifth-root estimate for \(n\ge243\).}
Write \(x=n^{1/5}\ge3\) and \(r_0=1/(9x)\).
Use \(K=\lceil3x\rceil,\ K_+=3x+1\).
Both \(K_+/n\) and \(K_+r_0\) decrease, and
\eqref{eq:q} at \(x=3\) is below \(2/5\).
Consequently \eqref{eq:near} is largest at \(x=3\).
For \(m\ge K+1\), the square of the base in
\eqref{eq:fockbound} is at most
\[
 \frac{e^{5/2}}{81}\left(1+\frac1{3x+1}\right)
       \left(x^{-2}+\sqrt{2/3}\right)
 <(41/100)^2 .
\]
The upper bound decreases in \(x\). At \(x=3\) the inequality follows
from the rational upper bounds \(3491/1000\) for \(e^{5/4}\) and
\(817/1000\) for \(\sqrt{2/3}\).
The tail divided by \(r_0^2\) is bounded by
\(81x^2(41/100)^{3x+1}/(1-41/100)\).
Its logarithmic derivative \(2/x+3\log(41/100)\) is negative,
since \((100/41)^9>37/5>e^2\).
Evaluation of \eqref{eq:master} at \(x=3\) gives a lower bound
greater than \(13/20\).
For \(243\le n\le10^7\), the fifth-root radius contains the
seventh-root radius, since \(10^{14}9^{35}<24^{35}\).

\paragraph{Orders \(n\ge10^7\).}
Put \(x=n^{1/7}\ge10,\ r_0=1/(24x),\
K=\lceil5x\rceil,\ K_+=5x+1\).
As before, \eqref{eq:q} and \eqref{eq:near} decrease in \(x\);
now \(q<1/4\) at \(x=10\).
For \(K+1\le m\le n/162\), we have \(m\ge5x+1\ge51\) and
\[
 9r_0n^{1/4}/m^{3/4}<1/8,\qquad 32r_0\le2/15.
\]
Also \(e^{\sqrt m/e}\le(11/10)^m\) because
\(e>27/10,\ 15^2<51(27/10)^2\), and \(e^{1/15}<11/10\).
The estimate \(4(m+1)^2\le(6/5)^m\) holds at \(m=51\)
and propagates by the ratio \(((m+2)/(m+1))^2\le(53/52)^2<6/5\).
With \(e^{3/4}<1059/500\), \eqref{eq:mix} has effective base
below \(2/5\). The normalized sum is bounded by
\(576x^2(2/5)^{5x+1}/(1-2/5)\), decreasing for \(x\ge10\)
since \((5/2)^{25}>e\).

For \(m>n/162\), \eqref{eq:nuclear}, \(w_{n,m}\le e^m\) and
\(\|E\|_{S_1}\le\sqrt n\,r_0\) give a base at most
\[
 \frac{37}{5}\left(1+\frac{162}{\sqrt n}\right)r_0 < 1/20.
\]
The normalized sum is at most
\(576x^2(1/20)^{x^7/162}/(1-1/20)\).
Its logarithmic derivative is \(2/x-7x^6\log(20)/162<0\).
At \(x=10\) we may bound it by using exponent \(100\).
Inserting the three bounds into \eqref{eq:master} at \(x=10\)
gives a lower bound greater than \(999/1000\).

The endpoint comparisons in the three cases are rational inequalities.
In the order displayed their lower bounds exceed \(0.288\), \(0.655\)
and \(0.9999\). They can be checked using
\(d_m=\sum_{j=0}^m(-1)^jm!/j!\)
and a Taylor sum for each exponential upper bound. The remainder after
degree \(28\) is at most the first omitted term divided by \(1-x/30\)
for the positive arguments \(x\) used here.
This proves strict positivity for the punctured ball.
At \(A=J_n\) the normalized difference vanishes. Equation \eqref{eq:reduce}
then completes the proof of Theorem~\ref{thm:radius}.

\subsection*{A constant-radius consequence of contemporary work}
The public coefficient theorem \cite{centered} gives
\(|e_m(E)|\le2\cdot200^m r^m\) for centered complex matrices,
in particular for our real \(E\). In \eqref{eq:master} at \(r_0=1/1000\),
bound \(B_m\) for \(5\le m\le60\) by \(m!(3r_0)^m\) from
\eqref{eq:mobius} and \(w_{n,m}\le e^m\).
Consecutive bounds have ratio at most \(60(3r_0)<1/5\).
For \(m\ge61\), use \(B_m\le2(600r_0)^m\).
The sum of both geometric bounds, divided by \(r_0^2\), is at most
\[
 \frac{5!(3r_0)^5}{(1-1/5)r_0^2}
 +\frac{2(600r_0)^{61}}{(1-600r_0)r_0^2}.
\]
With \(n=5\) in the remaining bounds of \eqref{eq:master}, the
result exceeds \(2/3\). Thus the constant radius \(1/1000\) holds
for every \(n\ge5\), as a consequence of \cite{centered}.
Combining this with Theorem~\ref{thm:radius} gives the pointwise
guarantee \(\max\{1/1000,1/(24n^{1/7})\}\).

\section{A quartic sum of squares in order five}\label{sec:sos}
Use \(n=5\), and define
\[
 F=r^4,\quad R_2=\sum_iR_i^2,\quad C_2=\sum_jC_j^2,\quad
 T=\|EE^\T\|_\F^2,\quad S_4=\sum_{ij}E_{ij}^4 .
\]
Let \(P=I-J_5,\ b_i=Pe_i,\ d_i=b_i b_i^\T-P/5\).
On \(U\otimes U\), use orthogonal projections \(P_0,P_1,P_2,P_a\)
onto the scalar line spanned by \(P/2\), the span of the \(d_i\),
its remaining symmetric complement, and the alternating subspace.
The Gram matrix of the \(d_i\) is \((3/5)P\).
Thus \(P_1=(5/3)\sum_i d_i\langle d_i,\cdot\rangle\).
These four equivariant projectors have ranks \(1,4,5,6\).
On \(E^{\otimes2}\), after grouping the row and column indices,
the tensor products of the first three on both sides and \(P_a\otimes P_a\)
give ten orthogonal components, since simultaneous exchange fixes
\(E^{\otimes2}\). Write \(p_{ij}\) for the squared norm of each
component. Contracting against \(P/2\) and the \(d_i\) gives
\begin{align*}
 p_{00}&=F/16,\quad p_{10}=5R_2/12-F/12,\quad
 p_{20}=T/4-p_{00}-p_{10},\\
 p_{11}&=\tfrac{25}{9}\sum_{ij}
   (E_{ij}^2-R_i/5-C_j/5+r^2/25)^2,\\
 p_{12}&=\tfrac53(R_2-T/5)-p_{10}-p_{11},\quad p_{aa}=(F-T)/2 .
\end{align*}
For \(p_{12}\) the total one-sided squared norm is
\((5/3)\sum_i\|E^\T d_iE\|_\F^2=(5/3)(R_2-T/5)\).
For \(p_{aa}\) the inner product with the row swap is \(T\).
Transpose gives the missing off-diagonal components, and \(p_{22}\)
is \(F\) minus the other nine. The invariant quartics are spanned by
\((F,R_2,C_2,T,S_4)\): average over the row and column groups independently,
write their coordinate equalities as set partitions of four slots,
discard singletons by the zero sums, and quotient by simultaneous slot
permutation. The single-block partition and the three pairings give
five orbits of pairs. These are precisely the displayed invariants.
Their independence follows from the rank-five evaluation matrix in
the accompanying round-six check.
Direct substitution gives for any \(X=PXP\)
\[
 \tfrac{27}{200}\|X\|_\F^4-e_4(X)
 =\tfrac{27}{100}(p_{10}+p_{01}+p_{12}+p_{21})+\tfrac7{50}p_{aa}\ge0 ,
\]
where the projectors on the right now act on \(X^{\otimes2}\).

Ryser inclusion--exclusion with complementary subsets gives
\[
 \permanent(E)=2\sum_j\prod_iE_{ij}
                 -2\sum_{a<b}\prod_i(E_{ia}+E_{ib}).
\]
For a zero-sum five-vector \(y\),
\(|\prod_i y_i|\le[2/(25\sqrt{30})]\|y\|^5\).
Indeed, if none vanish, use arithmetic--geometric mean on its \(p\)
positive and \(q=5-p\) negative magnitudes, with common group sum at
most \(\sqrt{pq/5}\|y\|\). The larger bound is at \(p=2,3\).
Put \(s_{ab}=\|E_{:a}+E_{:b}\|^2\).
Then \(C_j\le4r^2/5\) and \(s_{ab}\le6r^2/5\), by applying
\(\|E\|_\F\) to the projected coordinate or pair indicator.
Expanding the squares with \(\sum_j E_{:j}=0\) gives
\(\sum s_{ab}=3r^2\) and \(\sum s_{ab}^2=F-3C_2+2T\).

Take \(t_0=9/20,\ t_1=137/125\). Let \(q(x)=a x^2+b x+c\)
match \(x^{5/2}\) and its derivative at \(t_0^2\) and its value at
\(t_1^2\). Then
\begin{gather*}
 q(t^2)-t^5=(t-t_0)^2(t_1-t)(t^2+u t+v),\\
 u=t_1+2t_0-a>0,\quad v=c/(t_0^2t_1)>0 .
\end{gather*}
The coefficients are rational. For example,
\[
 a=\frac{t_1^5-t_0^5-(5/2)t_0^3(t_1^2-t_0^2)}{(t_1^2-t_0^2)^2}.
\]
Since \(t_1^2>6/5\), the bound applies to \(s_{ab}/r^2\).
Using \(k=1461/50000>4/(25\sqrt{30})\) and
\(s=1789/2000>\sqrt{4/5}\), and averaging the resulting bounds
for \(E\) and \(E^\T\), gives
\[
 |\permanent(E)|\le r L(E),\qquad
 L=k\big[(a+3b+10c)F+(s-3a)(R_2+C_2)/2+2aT\big].
\]
In particular \(L\ge0\). Set \(\rho=51/100\).
The quartic \(Q=(125/12)e_4(E)-(5/8)T\) has coefficient vector
\((125/96,-125/16,95/48,125/8)\) in the basis \((F,R_2+C_2,T,S_4)\).
For the coefficients \((q_0,q_1,q_2,q_3)\) of \(Q-(625/12)\rho L\),
use
\begin{gather*}
 \beta=-\tfrac45(q_1+q_3/5),\quad
 \alpha=\tfrac9{25}q_3-\beta,\quad
 \gamma=\tfrac43\beta-2q_2,\\
 \lambda=q_0-\alpha/9-73\beta/144-\gamma/2 .
\end{gather*}
Substituting gives the identity
\begin{equation}\label{eq:sos}
 Q-(625/12)\rho L=\lambda F+\alpha p_{11}+\beta p_{22}+\gamma p_{aa}.
\end{equation}
All three projector weights are positive. The constant is
\[
 \lambda=-\frac{55353904747509023}{19120928000000000}.
\]
For \(r\le\rho\), the left side with \(\rho\) replaced by \(r\)
is at least \(\lambda F\), since \(L\ge0\).

It remains to bound the Gram terms of degree six and higher in \(E\).
For a zero-sum five-vector \(y\),
\(|\sum y_i^3|\le3\|y\|^3/(2\sqrt5)\).
On the unit sphere in \(U\), Lagrange multipliers give two coordinate
values of multiplicities \(p,5-p\), with cubic sum
\((5-2p)/\sqrt{5p(5-p)}\). Applying the bound to each row of \(G\)
and using \(\|G_{i:}\|\le(2/\sqrt5)\|G\|_\F\) yields
\(e_3(G)\le(2/5)r^6\).
The quartic SOS gives \(e_4(G)\le(27/200)r^8\).
The Gaussian identity and arithmetic--geometric mean give
\[
 \permanent(G)\le 5^{-5}\E\|\alpha\|^{10}
   =5^{-5}5! h_5(\sigma_1^2,\ldots,\sigma_4^2)\le c_5 r^{10},
\]
where \(\alpha\) has covariance \(G\).
Combining \eqref{eq:cubic}, \eqref{eq:sos} and \eqref{eq:expansion},
and discarding the normalized square as in \eqref{eq:master}, gives
\[
 \frac{H_5(A)}{c_5^2r^2}\ge
   \tfrac56+\lambda r^2-\tfrac56r^4-\tfrac{45}{64}r^6-r^8 .
\]
This expression decreases for \(r\ge0\) and exceeds \(7/1000\)
at \(r=51/100\) by exact substitution. This proves Theorem~\ref{thm:sos}.

\section{Computational certification in order five}\label{sec:cert}
We represent a permutation by its list of images, ordered
lexicographically with the identity first. A mixture of fewer than
six distinct permutations can be extended to a six-element set
by assigning zero to the new weights. Under independent row and
column permutations, \(H_5\) is invariant. We use the action
\((a,b):p\mapsto apb\), equivalently the usual left--right action
with inverse in the right coordinate.

\subsection{Enumeration and completeness}
For each of the \(14{,}400\) actions on the \(120\) permutations,
its cycles of lengths \(\ell\) give the fixed-subset polynomial
\(\prod_{\ell}(1+z^\ell)\). Burnside's lemma, applied to the
coefficient of \(z^6\), gives \(3{,}697{,}214{,}400/14{,}400
=256{,}751\). To canonicalize an individual subset, choose in turn
each member to map to identity, let the left permutation range over
all \(120\) possibilities, and solve for the unique right permutation.
Take the lexicographically least sorted image. It must contain the
identity, since some image does. The number of actions producing
that least image is the stabilizer size. All supplied representatives
were recanonicalized into one common set. The stabilizers were
recomputed and the orbit sizes summed.

A disconnected support can be assumed to contain identity. Its
components then become components on the five positions after
contracting the identity matching, and a smallest component has size
one or two. After conjugation it is a fixed initial block of that
size. The remaining five permutations can therefore be enumerated
in \(S_1\times S_4\) or \(S_2\times S_3\), with the identity already
included. The independent orbit check uses these two enumerations
and removes duplicates after canonicalization. This yields
\(336\) orbits of total size \(3{,}456{,}900\).
The classes and independently checked counts are
\begin{center}
\begin{tabular}{lrrr}
Support class & Orbits & Subsets & Leaves\\ \hline
Contains a Latin set & 19 & \(154{,}560\) & \(7{,}448\)\\
Disconnected & 336 & \(3{,}456{,}900\) & \\
Other connected supports & \(256{,}396\) & \(3{,}649{,}134{,}000\)
  & \(5{,}716{,}336\)\\ \hline
Total & \(256{,}751\) & \(3{,}652{,}745{,}460\) & \(5{,}723{,}784\)
\end{tabular}
\end{center}
The orbit-size total equals \(\binom{120}{6}\); disjointness and this
total prove completeness.

\subsection{Disconnected supports}
A disconnected union of permutation supports can be brought to
a nontrivial block sum by row and column permutations. For a block
of size \(d\), let \(H_d\ge0\) be the corresponding Gram bound.
Independently permuting rows and columns leaves both permanents in
\(H_d\) invariant. For a split into orders \(j\) and \(5-j\),
multiplicativity gives the lower bound \(c_j c_{5-j}>c_5\) for
\(\permanent(A)^2/\permanent(AA^\T)\).
The strict inequality follows because
\(\binom{5}{j}(j/5)^j(1-j/5)^{5-j}<1\).
The blocks of orders one and two satisfy the Gram bound directly.
For order two, with \(A_{11}=a\), the difference is \((2a-1)^2/2\).
For order three, subtract the least entry times the all-ones
matrix and permute it to position \((1,1)\). The remainder is a
nonnegative combination of the four permutations avoiding that
position, by the Birkhoff decomposition. Sort the four weights
and use their successive differences as new coordinates.
The resulting \(24\) cones have an exact coefficient check for
\(9\permanent(A)^2-2\permanent(AA^\T)\). Every coefficient is
nonnegative, each pure sixth power for the four differences is
positive, and the pure sixth power along the uniform direction
vanishes. The stand-alone order-three certificate is replayed by
the round-two verifier. The block of order four uses the stronger
Gram theorem \texttt{Gyires.permanent\_gram\_le} of Ozols~\cite{ozols}.

\subsection{Exact coefficient certificates for connected supports}
For \(A(t)=\sum_{i=0}^5t_iP_i\), use the homogeneous polynomial
\begin{equation}\label{eq:integer}
 625\permanent(A(t))^2-24\permanent(A(t)A(t)^\T).
\end{equation}
On the simplex it is \(625H_5(A(t))\).
A tree node labelled by an edge \(i<j\) makes two substitutions.
One replaces \(t_i\) by \(y_i+y_j\), the other replaces \(t_j\)
by \(y_i+y_j\), leaving the other variables at \(y_k\)
in each substitution. The two maps cover \(t_i\ge t_j\)
and \(t_j\ge t_i\), and together cover the entire orthant.
After normalizing the rays this is a bisection of the simplex at
the chosen edge midpoint in the current coefficient coordinates.
The nonnegative monomial coefficients at leaves are equivalent
to nonnegative homogeneous Bernstein coefficients, whose basis
monomials differ by positive multinomial factors. For an ordinary
leaf all six pure tenth powers are positive, which proves strict
positivity at all nonzero nonnegative coordinates.

For a subset containing \(J_5\), the five disjoint permutation
matrices in a Latin set give the uniform vertex after averaging.
Conversely each row must have five occupied columns in any
representation of \(J_5\). If six distinct weights were positive,
each row would consist of four singleton weights \(1/5\) and
one pair of weights totalling \(1/5\). The two weights below
\(1/5\) would occur together in every row, so their permutations
would agree. Thus the positive support is a Latin set of five with
uniform weights. Two different Latin sets cannot share four
permutations because their fifth is the complement of the same
four permutation supports.

In the \(19\) Latin orbits use the \(120\) decreasing orders of
the five Latin weights. Each ordering cone has generators
\(12\one\one^\T\), the four prefix sums of lengths \(4,3,2,1\)
scaled by \(15,20,30,60\), respectively, and the extra permutation
scaled by \(60\). Each has line sum \(60\). Coefficient trees record
which leaves retain the uniform ray. On a leaf that retains it,
the pure uniform power is zero, each mixed power \(y_0^8y_k^2\)
for \(k\ne0\) is positive, and so is every nonuniform pure
power \(y_k^{10}\). These last powers certify the face \(y_0=0\).
If \(y_0>0\), the mixed powers also give strictness off the uniform ray.
Every other leaf has all pure powers positive.
The uniform ray is retained by the first child of a split, and by
the second child precisely when the smaller edge index \(i\) is nonzero.

The coefficient generator used Ryser expansion. The independent
replays reconstruct \eqref{eq:integer} by direct summation over
the \(120\) permutations, followed by integer convolutions and
binomial substitutions on each branch. Positive common divisors
may be removed without affecting any sign.
Readers can recover the full binary tree from its prefix string;
the verifier requires exactly two children at each split and
consumes the entire string. The audited signed 128-bit implementation
checks input coefficients before each split. A target coefficient
receives at most \(3003\) summands, each bounded in absolute value
by \(2^{10}\) times the largest input coefficient, so the input
limit \(2^{104}\) makes all intermediate sums smaller than \(2^{126}\).
At the root \((625+24)360^{10}<2^{96}\) bounds absolute
coefficients and the preceding convolution sums, by evaluating
the two nonnegative permanent polynomials at all variables one
and using the line sum at most \(360\). The large replays reported
leaf widths up to \(39\) bits for ordinary cones and \(74\) bits
for the Latin cones after content reduction. Negative controls
reject a replaced normalization constant and a one-leaf truncation
of a certificate requiring subdivision.

This proves the Gram bound and strict equality condition on every
six-permutation simplex. Transposition preserves the class of
mixtures, hence \eqref{eq:reduce} proves Theorem~\ref{thm:six}.
The order-five Birkhoff polytope has dimension \(16\). Its
Carath\'eodory bound is \(17\) summands. The union of six-vertex
simplices has empty relative interior in the full polytope.

\section{Reproducibility}
The accompanying audit includes a zero-dependency Python
coefficient and endpoint check and a separate C++ enumeration.
From the problem directory, run
\begin{quote}\ttfamily\footnotesize
python final\_audit/verify\_analytic.py\\
python final\_audit/prepare\_replays.py /tmp/gyires\\
c++ -O3 -std=c++17 final\_audit/orbit\_audit.cpp -o orbits
\end{quote}
The orbit check takes the five-permutation certificate and the prepared
\texttt{k6-files.txt} manifest as arguments. The full commands, including
the coefficient replays, appear in the audit's reproducibility guide.
The native runs used Python 3.12 and Clang 22.1.8 with exact arithmetic.
The independent orbit check also recovers all \(13{,}710\)
five-permutation orbits and \(190{,}578{,}024\) subsets.
The historical five-permutation replay covers \(149{,}771\)
non-Latin leaves, with the two Latin classes verified separately.
The validation is computer-assisted; the order-five statements
have not been formalized in a proof assistant.

\section{Open problems}
Does the Gram inequality hold on all of \(\Omega_5\)?
Does the original ratio inequality hold on all of \(\Omega_n\) for
\(n\ge5\)? A local question is how large a uniform Frobenius
radius one can guarantee. Another is whether a finite family of
larger permutation simplices can cover the remaining order-five
cases with feasible exact certificates.

\section*{Code and Data Availability}
The exact certificate inputs, independent verifiers and replay instructions are
available in the \href{https://github.com/V0idream/0017-gyires-reproducibility/tree/9fa4f117e192f29a11aa216c5392aea9d633ce93}{public reproducibility repository}
at the following fixed revision:
\begin{quote}\footnotesize\ttfamily
9fa4f117e192f29a11aa216c5392aea9d633ce93
\end{quote}
The repository is distributed under CC BY 4.0.

\section*{AI use disclosure}
Google Gemini developed the ten research rounds and their
proof candidates and certificate code. OpenAI Codex independently
audited the arguments, strengthened the certificate checks, ran
the exact replays, and prepared the manuscript. The human project
team selected the research problem and commissioned the final audit.
The authors are responsible for reviewing the manuscript and approving
any submission. The authors confirm that they have checked and
understood some parts of the contribution.

\section*{Author information}
\noindent Jiayuan Wang (corresponding author), Independent Researcher\\
\href{mailto:250301086@cupl.edu.cn}{\texttt{250301086@cupl.edu.cn}},
\href{mailto:momentumofdreams@gmail.com}{\texttt{momentumofdreams@gmail.com}}\\
ORCID \href{https://orcid.org/0009-0006-6038-9961}{0009-0006-6038-9961}

\medskip
\noindent Qirui Zhu, Independent Researcher\\
\href{mailto:2025214823@mail.hfut.edu.cn}{\texttt{2025214823@mail.hfut.edu.cn}}\\
ORCID \href{https://orcid.org/0009-0002-9611-2834}{0009-0002-9611-2834}

\newpage
\begin{thebibliography}{99}
\bibitem{anari}
N. Anari, L. Gurvits, S. Oveis Gharan, and A. Saberi,
\emph{Simply exponential approximation of the permanent of positive
semidefinite matrices}, arXiv:1704.03486v1 (2017),
\href{https://arxiv.org/abs/1704.03486v1}{arXiv:1704.03486v1}.

\bibitem{chang}
D. K. Chang, \emph{On two permanental conjectures},
Linear Multilinear Algebra 26 (1990), no.~3, 207--213.
\href{https://doi.org/10.1080/03081089008817977}{doi:10.1080/03081089008817977}.

\bibitem{cheon}
G.-S. Cheon and I. M. Wanless,
\emph{An update on Minc's survey of open problems involving permanents},
Linear Algebra Appl. 403 (2005), 314--342.
\href{https://doi.org/10.1016/j.laa.2005.02.030}{doi:10.1016/j.laa.2005.02.030}.

\bibitem{egorychev}
G. P. Egorychev, \emph{Proof of the van der Waerden conjecture for
permanents}, Siberian Math. J. 22 (1981), no.~6, 854--859.
\href{https://doi.org/10.1007/BF00968054}{doi:10.1007/BF00968054}.

\bibitem{falikman}
D. I. Falikman, \emph{Proof of the van der Waerden conjecture regarding
the permanent of a doubly stochastic matrix}, Math. Notes 29 (1981),
no.~6, 475--479.
\href{https://doi.org/10.1007/BF01163285}{doi:10.1007/BF01163285}.

\bibitem{gyires}
B. Gyires, \emph{On permanent inequalities}, in
Combinatorics (Proc. Fifth Hungarian Colloq., Keszthely, 1976),
Colloq. Math. Soc. J\'anos Bolyai 18, North-Holland, 1978,
pp.~471--484.

\bibitem{han}
Y. Han and J. Niles-Weed, \emph{Approximate independence of
permutation mixtures}, arXiv:2408.09341v3 (2025).
\href{https://arxiv.org/abs/2408.09341v3}{arXiv:2408.09341v3}.

\bibitem{lavi}
Y. Lavi, \emph{Gyires's ratio inequality}, Minc's list research project,
\href{https://yair-lavi.com/mincs-list/conjecture-20/index.html}{Conjecture 20},
accessed 28 November 2026.

\bibitem{ozols}
C. Ozols, \emph{Gyires' permanent inequality for \(4\times4\)
doubly stochastic matrices}, public proof repository (2026),
\href{https://github.com/cozuya/gyires-permanent-4x4/tree/c8b83784f2e1f9c55aa33d0a491e56fbb01fd109}{version
\texttt{c8b8378}}.

\bibitem{centered}
Solved Conjectures research project,
\emph{A uniform bound for centered permanental coefficients},
public research note (2026).
\href{https://github.com/1337isnot1337/solved-conjectures/blob/d9431da829b31eb01887082c390cf37faef3f8a9/research/minc/nov20-independent/sign/centered_permanental_coefficients.md}{Fixed revision \texttt{d9431da8}}.

\bibitem{spectral}
Solved Conjectures research project,
\emph{Lih--Wang convexity inequality}, section The Gram comparison,
public research note (2026).
\href{https://github.com/1337isnot1337/solved-conjectures/blob/d9431da829b31eb01887082c390cf37faef3f8a9/research/minc/inequalities/uniform_chord_and_gram.md}{Fixed revision \texttt{d9431da8}}.

\bibitem{orbitprior}
Solved Conjectures research project,
\emph{Gyires's permanent inequality on positive-semidefinite permutation orbits},
public research note (2026).
\href{https://github.com/1337isnot1337/solved-conjectures/issues/139\#issuecomment-7055159110}{Public research record}.
\end{thebibliography}
\end{document}